\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\capH}{\mathcal C_{\mathrm H}}
\newcommand{\capM}{\mathcal M}
\newcommand{\capT}{\mathcal T}
\newcommand{\cl}{\operatorname{cl}}
\title{Helly capacity of finite relations:\\ completing triangular templates to minimal covers}
\author{Research directed by John Tripodo}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
How large can a cover be if removing any one of its columns leaves a
row uncovered? For a finite relation with no empty row, we determine
the exponential growth rate of this maximum under tensor powers.
First keep one copy of each inclusion-minimal row neighbourhood.
On this reduced relation the induced-matching number and the maximum order of a
triangular submatrix with nonzero diagonal have the same growth rate
as the original covering problem. The key step completes a prescribed
family of columns to a minimal cover while preserving a private row
for each column. A single deficient label in a word tells us how to
cover it without disturbing any of these rows.

For graphs of diameter two without universal vertices, take balls just below the diameter of each Cartesian power. The rate for their Helly numbers is the Helly capacity. The rook and Shrikhande graphs agree in
spectrum, distance distribution and one-copy Helly number, yet their
capacities are \(4\) and \(6\). The rook value is a special case of
the Hamming-ball theorem of Alon, Jin and Sudakov. A second cospectral pair has capacities
\(6\) and \(10\).
\end{abstract}

\section{Introduction}\label{sec:intro}

The Helly number of a family of sets is the largest size of an
inclusion-minimal subfamily with empty intersection. Take a finite
graph \(G\) of diameter two with no universal vertex, give \(V(G)^N\)
the \(\ell_1\) sum of the graph metrics, and consider the closed balls
of radius \(2N-\tfrac12\), just below the diameter \(2N\) of
\(V(G)^N\); balls of radius \(2N\) are the whole space. Let \(h_N(G)\) be the Helly number of this
family of balls. Concatenating the centres of two minimal families with empty
intersection gives another such family at the combined radius
\(2(N+M)-\tfrac12\) (Lemma~\ref{lem:basic}), so \(h_{N+M}(G)\ge h_N(G)h_M(G)\), and
the \emph{Helly capacity} \(\capH(G)=\lim_N h_N(G)^{1/N}\) exists.

\paragraph{A motivating example.}
The \(4\times4\) rook graph \(R=K_4\mathbin{\square}K_4\) and the
Shrikhande graph \(S\) are the standard pair of strongly regular graphs
with parameters \((16,6,2,2)\). They have the same adjacency and
Laplacian spectra, and every vertex sees the same distance distribution
\((1,6,9)\). The same remains true for all of their Cartesian powers.
Both have one-copy Helly number \(h_1=4\). Nevertheless
\[
  h_N(R)=4^N \quad\text{for every }N,\qquad\text{whereas}\qquad \capH(S)=6
\]
(Theorem~\ref{thm:rook}). The rook formula is already implied by
Alon, Jin and Sudakov~\cite[Theorem~1.1]{ajs}, since the \(N\)th
Cartesian power of \(R\) is the Hamming graph on four symbols in
dimension \(2N\). The capacity comparison with Shrikhande illustrates
structure that the spectrum, distance statistics and first power all miss.

\paragraph{The general law.}
At radius \(2N-\tfrac12\) a ball misses exactly the points that are far
from its centre in every coordinate. Hence \(h_N(G)\) depends only on
the far relation \(K_G=\{(x,y):d(x,y)=2\}\): it is the largest size of
an inclusion-minimal set of columns of \(K_G^{\otimes N}\) meeting every
row (Proposition~\ref{prop:metric}). We therefore work with an arbitrary
finite relation \(K\subseteq X\times Y\) with no empty row and with
three counts in its tensor powers: the largest inclusion-minimal cover
\(h_N(K)\), the largest induced matching \(m_N(K)\), and the largest
triangular template \(t_N(K)\). Always \(h_N\le m_N\le t_N\). Let
\(\cl(K)\) keep one row from each inclusion-minimal row neighbourhood.

\begin{theorem}[Main result]\label{thm:intro}
For every finite relation \(K\) with no empty row,
\[
  \capH(K)=\capM(\cl K)=\capT(\cl K),
\]
where \(\capM\) and \(\capT\) are the growth rates of \(m_N\) and
\(t_N\). If \(\cl(K)\) has a triangular template of size \(k\ge1\), then
\(h_{km}(K)\ge (km)!/(m!)^k\) for every \(m\ge1\).
\end{theorem}

The finite lower bound comes from a completion lemma
(Lemma~\ref{lem:completion}). Fix a triangular template
\((r_i,c_i)_{i\le k}\) and the column words of length \(M=\sum m_i\)
that use label \(i\) exactly \(m_i\) times. The corresponding row
words are private witnesses for these columns; this type-class step is
standard, including the balanced construction of Groenland et
al.~\cite[Lemma~7.1]{gmnpr} (see Section~\ref{sec:related}). An induced matching need not
cover anything else, however. The new point is that every other row word
has a label in deficit, and the deficit alone produces a column that
covers it while missing every designated witness. Pruning then yields
an inclusion-minimal cover containing the whole type class.

\paragraph{How to compute the rate.}
A matrix over any field whose nonzero entries are exactly the incidences
gives an upper bound by its rank. A triangular template in the reduced
relation gives a lower bound by its size. When the two agree we know
the capacity, even if the largest minimal cover at one copy is smaller.
The examples in Section~\ref{sec:cons} illustrate the distinction.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Graph & Minimal cover \(h_1\) & Matching \(m_1\) & Capacity \\
\midrule
Rook & 4 & 4 & 4 \\
Shrikhande & 4 & 4 & 6 \\
Cubelike \(\Gamma_6\) & 6 & 6 & 6 \\
Cubelike \(\Gamma_{10}\) & 8 & 8 & 10 \\
Dihedral & 8 & 9 & 13 \\
\bottomrule
\end{tabular}
\end{center}
The last row separates all three quantities. There is also an asymmetry
that no matching count alone can detect. Transposing a relation preserves
the induced-matching numbers but can change its Helly capacity by an
arbitrarily large factor (Proposition~\ref{prop:transpose}).

\section{Definitions and elementary facts}\label{sec:defs}

\subsection{Relations, covers and templates}

Let \(X\) and \(Y\) be finite nonempty sets and \(K\subseteq X\times Y\).
Write \(x\sim y\) for \((x,y)\in K\) and \(N(x)=\{y:x\sim y\}\) for the
neighbourhood of a row \(x\). Throughout, \(K\) has \emph{no empty row}:
\(N(x)\neq\varnothing\) for all \(x\). The \(N\)th tensor power
\(K^{\otimes N}\subseteq X^N\times Y^N\) relates \(x=(x_t)\) and
\(y=(y_t)\) when \(x_t\sim y_t\) for every \(t\); thus
\(N(x)=\prod_tN(x_t)\).

A set \(C\subseteq Y\) of columns is a \emph{cover} if every row is
related to some member of \(C\). A cover is inclusion-minimal exactly
when every \(c\in C\) has a \emph{private witness}: a row related to
\(c\) and to no other member of \(C\).

\begin{definition}\label{def:counts}
For \(N\ge1\) define:
\begin{enumerate}
\item \(h_N(K)\), the largest size of an inclusion-minimal cover for
\(K^{\otimes N}\);
\item \(m_N(K)\), the largest \(k\) for which there are rows
\(r_1,\dots,r_k\) and columns \(c_1,\dots,c_k\) of \(K^{\otimes N}\)
with \(r_i\sim c_j\iff i=j\) (an \emph{induced matching});
\item \(t_N(K)\), the largest \(k\) for which there are rows and columns
as above with \(r_i\sim c_i\) for all \(i\) and \(r_i\sim c_j\Rightarrow
j\le i\) (a \emph{triangular template} of size \(k\)).
\end{enumerate}
\end{definition}

The rows of a triangular template are distinct, and so are its columns:
\(r_i=r_j\) or \(c_i=c_j\) with \(i<j\) would give \(r_i\sim c_j\).

\begin{definition}\label{def:clutter}
\(K\) is a \emph{row clutter} if \(N(x)\not\subseteq N(x')\) whenever
\(x\neq x'\). The \emph{row reduction} \(\cl(K)\) is the restriction of
\(K\) to a set of rows containing exactly one representative of each
inclusion-minimal member of \(\{N(x):x\in X\}\). It is a row clutter,
and it is unique up to renaming rows.
\end{definition}

\begin{lemma}\label{lem:basic}
Let \(K\) be a finite relation with no empty row.
\begin{enumerate}
\item[(a)] \(1\le h_N(K)\le m_N(K)\le t_N(K)\le |X|^N\) for every \(N\).
\item[(b)] Each of \(h_N,m_N,t_N\) is supermultiplicative in \(N\).
Consequently the limits
\[
 \capH(K)=\lim_N h_N(K)^{1/N},\quad \capM(K)=\lim_N m_N(K)^{1/N},\quad
 \capT(K)=\lim_N t_N(K)^{1/N}
\]
exist and equal the suprema over \(N\), and
\(\capH(K)\le\capM(K)\le\capT(K)\).
\item[(c)] For every \(N\), the covers of \(K^{\otimes N}\) and of
\(\cl(K)^{\otimes N}\) are the same sets of column words. In particular
\(h_N(K)=h_N(\cl K)\) and \(\capH(K)=\capH(\cl K)\).
\item[(d)] A tensor product of row clutters with no empty rows is a row
clutter. In particular \(\cl(K)^{\otimes L}\) is a row clutter.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) All of \(Y^N\) is a cover because no row is empty, and a minimal
cover can be pruned from it, so \(h_N\ge1\). Choosing a private witness
for each member of a minimal cover gives an induced matching, and an
induced matching is a triangular template. Template rows are distinct,
so \(t_N\le|X|^N\).

(b) If \(C\) and \(C'\) are minimal covers in powers \(a\) and \(b\)
with private witnesses \(w(c)\) and \(w'(c')\), then \(C\times C'\)
covers the power \(a+b\) coordinatewise, and \((w(c),w'(c'))\) is a
private witness of \((c,c')\). Products of induced matchings are induced
matchings, and products of triangular templates, indexed
lexicographically, are triangular templates: \((r_i,r'_{i'})\sim
(c_j,c'_{j'})\) forces \(j\le i\) and \(j'\le i'\). Fekete's lemma
applied to the logarithms gives the limits; the inequalities follow
from (a).

(c) For each row \(x\) of \(K\) choose a retained row \(\bar x\) with
\(N(\bar x)\subseteq N(x)\); it exists because \(X\) is finite. For a row word
\(x\), the word \(\bar x=(\bar x_t)\) satisfies \(N(\bar x)\subseteq
N(x)\). Hence a set of column words meeting the neighbourhood of every
retained row word meets the neighbourhood of every row word. The
converse is trivial, so the two families of covers coincide, and so do
their inclusion-minimal members.

(d) Suppose \(\prod_tN(x_t)\subseteq\prod_tN(x'_t)\) in a tensor
product of row clutters. Since every factor \(N(x_t)\) is nonempty,
projecting to coordinate \(t\) gives \(N(x_t)\subseteq N(x'_t)\), so
\(x_t=x'_t\) for all \(t\).
\end{proof}

\subsection{Fitting matrices}

A matrix \(B\in\F^{X\times Y}\) over a field \(\F\) \emph{fits} \(K\) if
\(B_{xy}\neq0\) exactly when \(x\sim y\).

\begin{lemma}\label{lem:rank}
If \(B\) fits \(K\), then every fitting matrix of \(K^{\otimes N}\)
over every field has rank at least \(t_N(K)\), and
\[
  h_N(K)\le m_N(K)\le t_N(K)\le \rank(B)^N .
\]
\end{lemma}

\begin{proof}
A triangular template of size \(k\) selects a \(k\times k\) submatrix of
any fitting matrix that is lower triangular with nonzero diagonal, hence
nonsingular. The Kronecker power \(B^{\otimes N}\) fits \(K^{\otimes N}\)
and has rank \(\rank(B)^N\).
\end{proof}

This is the support-rank argument familiar from Haemers' bound on the
Shannon capacity~\cite{haemers}; the relation and the covering
requirement here are different.

\begin{remark}[Triangular templates are not fooling sets]\label{rem:fooling}
A fooling set only requires that, for \(i\neq j\), the pairs
\((r_i,c_j)\) and \((r_j,c_i)\) are not both incidences. This is weaker
than triangularity, and \(t_N\) must not be replaced by the fooling-set
number. On \(X=Y=\Z/3\) let \(N(x)=\{x,x+1\}\). This is a row clutter,
and the diagonal pairs \((x,x)\) form a fooling set of size \(3\), so
fooling sets of size \(3^N\) exist in every power. But the circulant with
rows \((1,-1,0),(0,1,-1),(-1,0,1)\) fits \(K\) and has rank \(2\) over
\(\mathbb Q\), so \(\capH(K)\le\capT(K)\le2\) by Lemma~\ref{lem:rank}.
\end{remark}

\subsection{The metric dictionary}

\begin{proposition}\label{prop:metric}
Let \((V,d)\) be a finite metric space with integer distances and
diameter \(D\), in which every point has a point at distance \(D\). Let
\(K\subseteq V\times V\) be the relation \(d(x,y)=D\). Give \(V^N\) the
metric \(d_N(x,y)=\sum_t d(x_t,y_t)\). Then the Helly number of the
family of closed balls of radius \(ND-\tfrac12\) in \(V^N\) is
\(h_N(K)\).
\end{proposition}

\begin{proof}
Since distances are integers at most \(D\), \(d_N(x,c)>ND-\tfrac12\)
holds exactly when \(d(x_t,c_t)=D\) for every \(t\). So the complement
of the ball about \(c\) is the neighbourhood of the column \(c\) in
\(K^{\otimes N}\) (the relation is symmetric). A family of balls with
centres \(C\) has empty intersection exactly when \(C\) is a cover, and
it is a minimal such family exactly when \(C\) is a minimal cover.
Two different centres in a minimal family have different balls, since
their columns have different private witnesses.
\end{proof}

For a graph \(G\) of diameter two without universal vertex we write
\(K_G\) for the far relation, \(h_N(G)=h_N(K_G)\) and
\(\capH(G)=\capH(K_G)\). Since \(K_G\) is the adjacency relation of the
complement \(\overline G\), a minimal cover of \(K_G^{\otimes N}\) is an
inclusion-minimal total dominating set of the direct power
\(\overline G^{\times N}\), and \(h_N(G)\) is the upper total domination
number of that direct power.

\section{The completion lemma and the capacity law}\label{sec:main}

To see the difficulty, take two template labels, each used once.
The protected columns are \((c_1,c_2)\) and \((c_2,c_1)\). Their witnesses
are \((r_1,r_2)\) and \((r_2,r_1)\). To cover \((r_1,r_1)\), choose
\(y\in N(r_1)\setminus N(r_2)\) and add \((y,y)\). Each witness contains
\(r_2\) somewhere, so neither sees the new column. The same argument
works even when a label is missing from just one of its required positions.

\begin{lemma}[Safe-column completion]\label{lem:completion}
Let \(R\) be a row clutter with a triangular template
\((r_i,c_i)_{i=1}^k\). Let \(m_1,\dots,m_k\) be nonnegative integers with
\(M=\sum_im_i\ge1\). Let \(\mathcal C\) be the set of column words
\((c_{a_1},\dots,c_{a_M})\) in which every label \(i\) occurs exactly
\(m_i\) times. Then \(R^{\otimes M}\) has an inclusion-minimal cover
containing \(\mathcal C\). In particular
\[
  h_M(R)\ \ge\ |\mathcal C|\ =\ \frac{M!}{m_1!\cdots m_k!}.
\]
\end{lemma}

\begin{proof}
Since the template columns are distinct, \(|\mathcal C|\) is the stated
multinomial coefficient. For \(c=(c_{a_t})_t\in\mathcal C\) put
\(w(c)=(r_{a_t})_t\).

\emph{Step 1: \(w(c)\) is private within \(\mathcal C\).}
This is the prescribed-multiplicity version of the balanced
half-induced matching construction in~\cite[Lemma~7.1]{gmnpr}.
Certainly \(w(c)\sim c\). If \(w(c)\sim c'\) with \(c'=(c_{b_t})_t\in\mathcal C\),
then \(b_t\le a_t\) for every \(t\) by triangularity. Both label words
have the same label counts, so \(\sum_tb_t=\sum_ii\,m_i=\sum_ta_t\).
Hence \(b_t=a_t\) for all \(t\), and \(c'=c\).

\emph{Step 2: safe columns cover every other row.} Call a column word
\(y\) \emph{safe} if \(w(c)\not\sim y\) for all \(c\in\mathcal C\). Let
\(x\) be a row word. If \(x\) contains exactly \(m_i\) copies of
\(r_i\) for every \(i\), then \(x=w(c)\) for some \(c\in\mathcal C\)
and is covered. Otherwise, since the \(r_i\) are distinct and there are
only \(M\) positions, some label \(i\) is in deficit: \(x\) has fewer
than \(m_i\) coordinates equal to \(r_i\). Define \(y\) coordinatewise:
if \(x_t=r_i\), put \(y_t=c_i\); if \(x_t\neq r_i\), choose
\(y_t\in N(x_t)\setminus N(r_i)\), which is possible because \(R\) is
a row clutter. Then \(x\sim y\). For any \(c\in\mathcal C\), the word
\(w(c)\) has \(m_i\) coordinates equal to \(r_i\), while \(x\) has fewer;
so at some coordinate \(t\) we have \(w(c)_t=r_i\neq x_t\), and there
\(y_t\notin N(r_i)\). Thus \(y\) is safe.

\emph{Step 3: pruning.} By Step~2, \(\mathcal C\) together with all safe
columns is a finite cover. In it, \(c\in\mathcal C\) is the only column
related to \(w(c)\): Step~1 excludes the rest of \(\mathcal C\), and
safety excludes the safe columns. Remove redundant columns one at a time
until the cover is inclusion-minimal. A column \(c\in\mathcal C\) is
never redundant, since without it \(w(c)\) is uncovered. So the final
minimal cover contains \(\mathcal C\).
\end{proof}

Only one label in deficit is used, and the row-clutter hypothesis
enters only to choose \(y_t\in N(x_t)\setminus N(r_i)\). The proof
therefore needs only the weaker condition that no template row's
neighbourhood contains the neighbourhood of any other row:
\(N(x)\not\subseteq N(r_i)\) for all \(i\) and all \(x\neq r_i\).

\begin{theorem}[Capacity law]\label{thm:law}
For every finite relation \(K\) with no empty row,
\[
  \capH(K)=\capM(\cl K)=\capT(\cl K).
\]
Moreover, if \(\cl(K)^{\otimes L}\) has a triangular template of size
\(k\), then for all \(m\ge1\) and \(0\le r<Lk\),
\[
  h_{Lkm+r}(K)\ \ge\ \frac{(km)!}{(m!)^k}\,h_1(K)^r
  \ \ge\ \frac{k^{km}}{(km+1)^k}\,h_1(K)^r .
\]
\end{theorem}

\begin{proof}
Put \(R=\cl(K)\). By Lemma~\ref{lem:basic}(b),(c),
\(\capH(K)=\capH(R)\le\capM(R)\le\capT(R)\).

By Lemma~\ref{lem:basic}(d), \(R^{\otimes L}\) is a row clutter, and
its \(km\)th tensor power is \(R^{\otimes Lkm}\). Lemma~\ref{lem:completion}
with all \(m_i=m\) gives \(h_{Lkm}(R)\ge(km)!/(m!)^k\). Taking the product
with \(r\) copies of a largest one-copy minimal cover
(Lemma~\ref{lem:basic}(b)) and using \(h_N(K)=h_N(R)\) gives the first
inequality. For the second, the multinomial coefficients for count
vectors summing to \(km\) add to \(k^{km}\), and there are at most
\((km+1)^k\) such vectors. The balanced coefficient is the largest: if \(a_i\ge a_j+2\), replacing
\((a_i,a_j)\) by \((a_i-1,a_j+1)\) multiplies the coefficient by
\(a_i/(a_j+1)>1\).

Now take \(k=t_L(R)\). Then
\(h_{Lkm}(R)^{1/(Lkm)}\ge k^{1/L}(km+1)^{-1/(Lm)}\to k^{1/L}\) as
\(m\to\infty\). Since \(\capH(R)\) is the limit of the whole sequence,
\(\capH(R)\ge t_L(R)^{1/L}\) for every \(L\), hence
\(\capH(R)\ge\capT(R)\).
\end{proof}

\begin{remark}[The reduction is necessary]\label{rem:necessary}
Let \(X=\{1,2\}\), \(Y=\{a,b\}\), \(N(1)=\{a\}\) and \(N(2)=\{a,b\}\).
The pairs \((1,a),(2,b)\) form a triangular template, and there are two
rows, so \(\capT(K)=2\); by the type-class step also \(\capM(K)=2\).
But in every power the row word \(1^N\) forces the column \(a^N\) into
every cover, and \(a^N\) meets every row word. Hence \(h_N(K)=1\) and
\(\capH(K)=1=\capT(\cl K)\). The theorem also does not assert equality of
the three counts at a fixed power: Proposition~\ref{prop:dihedral}
gives a row clutter with \(h_1<m_1<\capH\).
\end{remark}

\section{Consequences and examples}\label{sec:cons}

\begin{corollary}[Exact capacity from a fit and a template]\label{cor:exact}
Let \(K\) have no empty row. Suppose \(\cl(K)\) has a triangular
template of size \(\rho\) and \(K\) has a fitting matrix of rank
\(\rho\) over some field. Then
\[
  \capH(K)=\capM(K)=\capT(K)=\rho,\qquad
  h_{\rho m}(K)\ge\frac{(\rho m)!}{(m!)^\rho}\quad(m\ge1),
\]
and for every \(N\) the smallest rank of a fitting matrix of
\(K^{\otimes N}\), over all fields, is exactly \(\rho^N\). If
moreover \(h_1(K)=\rho\), then \(h_N(K)=\rho^N\) for every \(N\).
\end{corollary}

\begin{proof}
A template of \(\cl(K)\) is a template of \(K\), so \(t_N(K)\ge\rho^N\)
by Lemma~\ref{lem:basic}(b). Lemma~\ref{lem:rank} gives the upper bounds
\(\rho^N\) and the minimum-rank statement, and Theorem~\ref{thm:law}
with \(L=1\) gives the lower bounds for \(h\). If \(h_1=\rho\),
supermultiplicativity gives \(h_N\ge\rho^N\).
\end{proof}

\subsection{Transpose asymmetry}

Induced matchings and triangular templates are symmetric under
transposition (reverse the order of a template), so
\(\capM(K)=\capM(K^{\mathsf T})\) and \(\capT(K)=\capT(K^{\mathsf T})\).
Helly capacity is not.

\begin{proposition}\label{prop:transpose}
For \(k\ge1\) let \(K_k\) have rows \(1,\dots,k+1\), columns
\(0,1,\dots,k+1\), and neighbourhoods \(N(1)=\{1,\dots,k+1\}\) and
\(N(j)=\{0,j\}\) for \(2\le j\le k+1\). Then \(K_k\) has no empty row
or column, and
\[
  \capH(K_k)=k+1,\qquad \capH(K_k^{\mathsf T})=2 .
\]
The two capacities differ for every \(k\ge2\).
\end{proposition}

\begin{proof}
\(K_k\) is a row clutter: \(0\in N(j)\setminus N(1)\),
\(1\in N(1)\setminus N(j)\), and \(\{0,j\}\), \(\{0,j'\}\) are
incomparable for \(j\neq j'\). The pairs \((j,j)\) for
\(j=k+1,k,\dots,2\), followed by \((1,1)\), form a triangular template
of size \(k+1\): row \(j\ge2\) meets no column of \(\{1,\dots,k+1\}\)
other than \(j\). There are \(k+1\) rows, so
\(\capT(K_k)=k+1\), and Theorem~\ref{thm:law} gives \(\capH(K_k)=k+1\).

The rows of \(K_k^{\mathsf T}\) are the columns of \(K_k\), with
neighbourhoods \(\{1\}\) for column \(1\), \(\{1,j\}\) for column
\(j\ge2\), and \(\{2,\dots,k+1\}\) for column \(0\). The reduction keeps
exactly \(\{1\}\) and \(\{2,\dots,k+1\}\). These two rows are disjoint and
nonempty, so they form a triangular template of size \(2\); since
\(\cl(K_k^{\mathsf T})\) has only two rows, \(\capT(\cl K_k^{\mathsf T})=2\),
and Theorem~\ref{thm:law} gives \(\capH(K_k^{\mathsf T})=2\).
\end{proof}

\subsection{Rook versus Shrikhande}

Label the vertices of both graphs by \((a,b)\in(\Z/4)^2\), or by the
integer \(4a+b\). In the rook graph \(R\) the neighbours of a vertex are
the vertices differing from it in exactly one coordinate. The Shrikhande
graph \(S\) is the Cayley graph of \((\Z/4)^2\) with connection set
\(\pm(1,0),\pm(0,1),\pm(1,1)\)~\cite{shrikhande}.

\begin{theorem}\label{thm:rook}
The graphs \(R\) and \(S\) have the same Laplacian spectrum and the same
distance distribution from every vertex, and so do their \(N\)th
Cartesian powers for every \(N\). Both have \(h_1=4\). Nevertheless
\[
  h_N(R)=4^N,\qquad h_N(S)\le 6^N,\qquad
  h_{6m}(S)\ge\frac{(6m)!}{(m!)^6}\quad(m\ge1),
\]
so \(\capH(R)=4\) and \(\capH(S)=6\).
\end{theorem}

\begin{proof}
\emph{Spectra.} In each graph every pair of distinct vertices has exactly
two common neighbours (checked in Appendix~\ref{app:exact}), so both
adjacency matrices satisfy \(A^2=4I+2J\). The graphs are connected of
diameter two, the eigenvalue \(6\) belongs to the constant vector, and
the remaining eigenvalues are \(\pm2\), with multiplicities \(6\) and
\(9\) determined by the trace. Hence both Laplacian spectra are
\(0^{(1)},4^{(6)},8^{(9)}\) and both distance distributions are
\((1,6,9)\). Laplacian eigenvalues and distances add under Cartesian
products, so the powers agree as well.

\emph{The rook graph.} The graph \(R^{\square N}\) is the Hamming
graph on \(\{1,2,3,4\}^{2N}\) with Hamming distance. A closed ball of
radius \(2N-\tfrac12\) is exactly a Hamming ball of integer radius
\(2N-1\). By Alon, Jin and Sudakov~\cite[Theorem~1.1]{ajs}, its
Helly number is \(2^{(2N-1)+1}=4^N\).
We include the following separate short fit-and-cover proof to connect
this known identity to the general method and the formal certificates.
Two vertices are far exactly when they differ in both coordinates, so \(K_R=I^{c}\otimes I^c\), where \(I^c\) is the
inequality relation on four symbols. For distinct field elements
\(\alpha_1,\dots,\alpha_4\), the matrix \((\alpha_i-\alpha_j)_{ij}\) fits
\(I^c\) and has rank two. Any two distinct symbols form a minimal cover
of \(I^c\), each being the private witness of the other. Hence
\(h_1(K_R)\ge4\) and \(K_R\) has a fit of rank \(4\), and
Lemma~\ref{lem:basic}(b) with Lemma~\ref{lem:rank} gives
\(h_N(R)=4^N\).

\emph{The Shrikhande graph.} Its far moves, as integers, are
\[
   D=(2,6,7,8,9,10,11,13,14),
\]
and \(x\sim y\) in \(K_S\) when \(y-x\in D\). Represent \(\F_4\) as
\(\{0,1,2,3\}\) with \(2=\omega\), \(3=1+\omega\) and
\(\omega^2=1+\omega\). Give the moves of \(D\), in order, the weights
\((1,2,3,2,1,3,1,3,2)\) and let \(B_{xy}\) be the weight of \(y-x\)
(zero off \(D\)). Then \(B\) fits \(K_S\), and its rows are combinations
of six vectors: \(B_{xy}=\sum_{j=0}^5B_{xj}M_{jy}\) over \(\F_4\), with
\[
 M=\left(\begin{array}{*{16}{c}}
1&0&0&0&0&0&2&3&3&1&2&1&0&3&2&0\\
0&1&0&0&0&0&3&2&1&3&1&2&3&0&0&2\\
0&0&1&0&0&0&2&3&2&1&3&1&0&3&2&0\\
0&0&0&1&0&0&3&2&1&2&1&3&3&0&0&2\\
0&0&0&0&1&0&1&0&0&0&0&0&1&0&1&0\\
0&0&0&0&0&1&0&1&0&0&0&0&0&1&0&1
 \end{array}\right).
\]
So \(\rank B\le6\). The receiver--centre pairs
\[
  (0,2),\ (1,3),\ (5,12),\ (4,1),\ (3,5),\ (2,0)
\]
form a triangular template of size six. The relation \(K_S\) is a row
clutter: its rows have size nine and are distinct, since their
complements, the closed neighbourhoods, are distinct. Corollary~\ref{cor:exact}
with \(\rho=6\) gives the bounds for \(S\).

\emph{One copy.} An exhaustive search over families of centres
containing \(0\) (enough by vertex-transitivity) finds minimal covers of
size four and no five centres that all have private witnesses. Since
the private-witness property passes to subfamilies,
\(m_1(K_S)=h_1(K_S)=4\).
\end{proof}

\subsection{An isospectral pair on \texorpdfstring{\((\Z/2)^5\)}{(Z/2)\^{}5} with capacities 6 and 10}

Identify \((\Z/2)^5\) with \(\{0,\dots,31\}\) by binary expansion, so
that the group law is bitwise exclusive or. Let \(\Gamma_6\) and
\(\Gamma_{10}\) be the Cayley graphs with connection sets
\begin{align*}
 S_6&=\{3,6,7,9,10,14,15,17,19,20,21,22,23,24,26,28,29,30,31\},\\
 S_{10}&=\{2,3,5,6,7,8,9,10,11,13,14,20,21,25,26,27,28,29,30\}.
\end{align*}
Their far sets, the complements of \(S_6\cup\{0\}\) and
\(S_{10}\cup\{0\}\), are
\begin{align*}
 D_6&=\{1,2,4,5,8,11,12,13,16,18,25,27\},\\
 D_{10}&=\{1,4,12,15,16,17,18,19,22,23,24,31\}.
\end{align*}

\begin{theorem}\label{thm:cubelike}
\(\Gamma_6\) and \(\Gamma_{10}\) are connected, \(19\)-regular, of
diameter two, with adjacency spectrum
\(19^{(1)},3^{(9)},(-1)^{(16)},(-5)^{(6)}\) and distance distribution
\((1,19,12)\); the same agreement holds for all Cartesian powers. Their
Helly numbers satisfy
\[
  h_N(\Gamma_6)=6^N,\qquad h_1(\Gamma_{10})=8,\qquad
  \capH(\Gamma_{10})=10,\qquad
  h_{10m}(\Gamma_{10})\ge\frac{(10m)!}{(m!)^{10}}\quad(m\ge1).
\]
\end{theorem}

\begin{proof}
The spectrum of a Cayley graph on \((\Z/2)^5\) is
\(\{\sum_{s\in S}(-1)^{w\cdot s}\}_w\), and the distance distribution is
computed by breadth-first search; both are checked in
Appendix~\ref{app:exact}.

For \(\Gamma_6\), the \(0/1\) far matrix has rank \(6\) over \(\F_2\),
and the centres \(0,1,2,4,17,22\) form a minimal cover with private
witnesses \(2,17,7,22,21,23\), respectively. Lemmas~\ref{lem:basic}
and~\ref{lem:rank} give \(h_N(\Gamma_6)=6^N\). (This far relation is not
a row clutter: \(x\) and \(x+9\) have the same far set. No reduction is
needed here, because the rank bound is attained at one copy.)

For \(\Gamma_{10}\), give the elements of \(D_{10}\), in increasing
order, the \(\F_4\) weights
\[
 (\omega,1,\omega,1,1,\omega,1,\omega,1,\omega,\omega,1).
\]
The resulting
fitting matrix \(B_{xy}=\mathrm{wt}(x+y)\) has rank \(10\). The pairs
\[
 (9,8),(10,11),(4,0),(1,16),(3,2),(2,3),(16,1),(0,4),(8,9),(11,10)
\]
form a triangular template. The far relation is a row clutter: all far
sets have size twelve and no nonzero translation fixes \(D_{10}\).
Corollary~\ref{cor:exact} with \(\rho=10\) gives the capacity and the
finite lower bound. An exhaustive search through the centre \(0\) gives
\(h_1(\Gamma_{10})=m_1(\Gamma_{10})=8\).
\end{proof}

Thus two graphs whose Cartesian powers have the same adjacency and
Laplacian spectra and the same distance distributions have Helly
capacities in ratio \(5/3\), and for
\(\Gamma_{10}\) the capacity exceeds the largest one-copy induced
matching.

\subsection{A dihedral example: a one-copy gap that does not persist}

Let \(\mathbf D_{12}\) be the dihedral group of order \(24\), with
elements \((a,b)\in\Z/12\times\Z/2\), product
\((a,b)(c,d)=(a+(-1)^bc,\,b+d)\), and encoding \(a+12b\). Let
\(F=\{1,11,12,13,15,18\}\); it is closed under inverses. Let \(G\) be the
Cayley graph in which \(x\) and \(y\) are adjacent when
\(x^{-1}y\notin F\cup\{e\}\).

\begin{proposition}\label{prop:dihedral}
\(G\) is connected, vertex-transitive, \(17\)-regular and of diameter
two, and its far relation is \(x\sim y\iff y\in xF\). It satisfies
\[
  h_1(G)=8,\qquad m_1(K_G)=9,\qquad \capH(G)=13,\qquad
  h_{13m}(G)\ge\frac{(13m)!}{(m!)^{13}}\quad(m\ge1).
\]
\end{proposition}

\begin{proof}
Left multiplication acts transitively by automorphisms. Two
nonadjacent vertices have \(17\) neighbours each among the other \(22\)
vertices, hence common neighbours; so the diameter is two and the far
relation is as stated. Its \(24\) rows are distinct sets of size six,
so it is a row clutter. Over \(\F_5\), weighting the elements of \(F\)
in the listed order by \((1,1,2,1,1,2)\) gives a fitting matrix of rank
\(13\), and the pairs
\[
 (0,1),(1,0),(3,4),(14,8),(15,3),(17,5),(6,7),
 (13,10),(9,22),(4,17),(2,20),(7,6),(5,23)
\]
form a triangular template. Corollary~\ref{cor:exact} with \(\rho=13\)
gives the capacity statements. An exhaustive search through the centre
\(0\) gives \(h_1=8\) and \(m_1=9\).
\end{proof}

At one copy the largest induced matching is strictly larger than the
largest minimal cover, but the two rates coincide, as they must for
every row clutter by Theorem~\ref{thm:law}, and both exceed the
one-copy values.

\section{Related work}\label{sec:related}

\paragraph{Domination.} For a graph \(G\) of diameter two without a universal vertex, \(h_N(G)\) is
the upper total domination number of the direct power
\(\overline G^{\times N}\) (Section~\ref{sec:defs}). More generally,
\(h_1(K)\) is the upper transversal number of the hypergraph
\(\{N(x)\}\) (see, e.g., Henning and Yeo~\cite{henningyeo}), and
Kazemi~\cite[Theorem~9]{kazemi} records this correspondence for
open-neighbourhood hypergraphs. Kazemi also proves
the product inequality for upper total domination of direct (cross)
products~\cite[Theorem~8]{kazemi}, which is the graph case of the
supermultiplicativity in Lemma~\ref{lem:basic}(b); the analogous
inequality for upper domination of direct products is due to Bre\v{s}ar,
Klav\v{z}ar and Rall~\cite{bkr}. Dorbec, Henning and
Rall~\cite{dorbec} study upper total domination of \emph{Cartesian}
products, a different product. Applied to the closed-neighbourhood
relation \(I+A(G)\), whose tensor powers are the closed-neighbourhood
relations of strong powers, Theorem~\ref{thm:law} describes the growth
rate of the upper domination number \(\Gamma(G^{\boxtimes N})\) in the
same way; we do not pursue this here.

\paragraph{Hamming balls.} Alon, Jin and Sudakov~\cite{ajs} determine
the Helly number of equal-radius Hamming balls. Their Theorem~1.1
contains the rook formula in Theorem~\ref{thm:rook}; the fit-and-cover
proof here is an alternative proof of that special case. Our comparison
uses the distinct capacity of Shrikhande and the general relation law.

\paragraph{Induced matchings and triangular supports.} The equality
\(\capM=\capT\) for a single relation is known. In the terminology of
Groenland, Mannens, Nederlof, Piecyk and Rzazewski~\cite{gmnpr},
a triangular template is a half-induced matching (\(\mathrm{him}\))
of the incidence matrix, and \(\capM\) is their \(\mathrm{mimsup}\).
Their Lemma~7.1 uses balanced multiplicities to show
\(\mathrm{mimsup}(A)\ge\mathrm{him}(A)\).
Applied to every tensor power and using multiplicativity of
\(\mathrm{mimsup}\) under tensor powers (Lemma~7.2), this already gives
\(\capM\ge\capT\); the reverse inequality follows from inclusion.
Their construction is Step~1 of Lemma~\ref{lem:completion} for equal
quotas. The additional requirement of covering every row while
retaining the prescribed columns is addressed by Steps~2 and~3.
In the language of
Christandl, Vrana and Zuiddam, \(\capM(K)\) is the asymptotic subrank of
the support \(K\), and their Theorem~4.11, applied to a triangular
template and its diagonal, gives \(\capM\ge\capT\); the proof of their
Lemma~4.13 is the type-class argument of Step~1 of
Lemma~\ref{lem:completion}~\cite{cvz}. The idea goes back to
Strassen~\cite[Section~6]{strassen}. The same step appears in Chee, Le and
Ta~\cite[Lemma~4.8]{chee}. Support-rank upper bounds are the analogue of
Haemers' bound~\cite{haemers} for the Shannon capacity. What
Lemma~\ref{lem:completion} adds is that the type class can be completed
to a cover without losing any witness whenever the rows form a clutter.
By Lemma~\ref{lem:basic}(c) this costs nothing for \(\capH\), while
Remark~\ref{rem:necessary} shows that \(\capM\) and \(\capT\) of the
unreduced relation can be strictly larger.

\paragraph{Scope of the contribution.} The Hamming-ball formula,
balanced matching construction, and equality of the two matching
growth rates have the antecedents just described. The contribution
examined here is the extension of prescribed matching columns to a
minimal cover on a row clutter, the identification of the cover
capacity using row reduction, and the resulting comparisons and
examples. The strongly regular pair of Theorem~\ref{thm:rook} is
classical~\cite{shrikhande}. The literature search is limited and we
make no priority claim.

\appendix
\section{Finite computations and verification status}\label{app:exact}

The following script, which uses only the Python standard library and
requires Python 3.8 or later, checks every finite fact used in
Section~\ref{sec:cons}: the common-neighbour counts of the rook and
Shrikhande graphs, the rook base cover, the \(\F_4\) factorisation
\(B=B_{\cdot,0..5}M\), the spectra and distance distributions of
\(\Gamma_6\) and \(\Gamma_{10}\), the distance distribution of \(G\), the
claimed automorphisms, that each
displayed matrix fits its relation and has the stated rank, that each
displayed list of pairs is a triangular template, whether each relation
is a row clutter, and the one-copy values \(h_1\) and \(m_1\). The
search for \(h_1\) and \(m_1\) enumerates, by vertex-transitivity, only
families containing the centre \(0\), and extends a family only while
every member keeps a private witness; this is valid because the
private-witness property passes to subfamilies.

The general results---Lemma~\ref{lem:basic}, Lemma~\ref{lem:completion}
and Theorem~\ref{thm:law}---are proved above and are not consequences of
any finite search. They have, however, been formally verified
in the Lean~4 proof assistant (Lean~4.36.0, Mathlib), in the companion Lean package, checked with
\texttt{--trust=0} and warnings treated as errors; every declaration
below depends only on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. In namespace
\texttt{HellyCapacity}: Lemma~\ref{lem:basic}(a),(b), including
existence of the limits, is \texttt{lemma\_0\_1}; (c) is
\texttt{IsRowClutterRep.hN\_eq}; (d) is \texttt{clutterReduced\_tensorPow}
and \texttt{clutterReduced\_prodRel}; Lemma~\ref{lem:completion} (with
nonnegative quotas) is \texttt{lemma\_1\_1}; Theorem~\ref{thm:law},
including convergence of all three root sequences to the common value,
is \texttt{clutter\_equivalence}, and its finite bounds are
\texttt{theorem\_1\_quantitative}. The capacities are defined in Lean as
\(\sup_{N\ge1}\) of the \(N\)th roots, and \(X\) is assumed nonempty.
A separate Lean replay checks Theorem~\ref{thm:rook}'s concrete
separation: the literal graph-distance and closed-ball dictionary, the
two exact capacity limits, and equality of the adjacency and
combinatorial Laplacian characteristic polynomials. It checks the
finite-field fit used for the Shrikhande upper bound. Further Lean
checks cover the arbitrary-field fitting-rank inequality in
Lemma~\ref{lem:rank}, the exact-capacity criterion with a matching
triangular template, and the finite-relation capacities \(6,10,13\)
in the remaining examples. They do not cover Proposition~\ref{prop:metric}
in full generality, the exhaustive one-copy upper bounds for those
examples, the Cartesian spectra and distance distributions, or
Remark~\ref{rem:fooling}. The script below checks the finite data.

\paragraph{Code availability.} The \href{https://github.com/jjtripodo-lgtm/helly-capacity-lean/tree/da3dc094e662173b9dabe38fb5b76e26d9efd648}{Lean sources at commit \texttt{da3dc094e662}}
include the proofs and build instructions. The three targets in
\texttt{comparator.json} are the capacity law, the multinomial bound
and the quantitative bounds for a reduced relation.

\paragraph{Provenance.} John Tripodo directed the research and is
the responsible contributor. AI systems produced the mathematical
development, proofs, manuscript text and checks. The submission
claims no human mathematical authorship or human proof verification.

\begingroup\footnotesize
\begin{verbatim}
# Run with Python 3.8 or later, with assertions enabled.
if not __debug__: raise RuntimeError("Run without -O")
from collections import Counter, deque
from functools import reduce
from itertools import combinations
import operator
T4 = ((0,0,0,0), (0,1,2,3), (0,2,3,1), (0,3,1,2))  # F4: 2 = w, 3 = w+1
F4 = (lambda a, b: a ^ b, lambda a, b: T4[a][b], lambda a: (0,1,3,2)[a])
def Fp(p): return (lambda a, b: (a-b) % p, lambda a, b: a*b % p,
                   lambda a: pow(a, -1, p))
def rank(A, sub, mul, inv):              # Gauss-Jordan elimination
    A, r = [row[:] for row in A], 0
    for j in range(len(A[0])):
        p = next((i for i in range(r, len(A)) if A[i][j]), None)
        if p is None: continue
        A[r], A[p] = A[p], A[r]
        s = inv(A[r][j]); A[r] = [mul(s, a) for a in A[r]]
        for i in range(len(A)):
            if i != r and A[i][j]:
                f = A[i][j]; A[i] = [sub(a, mul(f, b)) for a, b in zip(A[i], A[r])]
        r += 1
    return r
def profile(n, conn, op):                # distance counts from vertex 0
    d, q = {0: 0}, deque([0])
    while q:
        x = q.popleft()
        for s in conn:
            y = op(x, s)
            if y not in d: d[y] = d[x] + 1; q.append(y)
    return Counter(d.values())
def check(n, far, act, fit, field, tri):
    V = range(n)                         # far[x] = row neighbourhood of x
    assert all(far[x] for x in V)
    clutter = all(not far[x] <= far[y] for x in V for y in V if x != y)
    assert all(act(g, y) in far[act(g, x)] for g in V for x in V for y in far[x])
    assert all(bool(fit[x][y]) == (y in far[x]) for x in V for y in V)
    assert all((c in far[r]) == (i == j) for i, (r, _) in enumerate(tri)
               for j, (_, c) in enumerate(tri) if i <= j)
    col = [sum(1 << x for x in V if y in far[x]) for y in V]
    best = [0, 0]                        # [m_1, h_1]; families through 0
    def dfs(cs, j, once, twice):         # cs: columns, each with a private row
        best[0] = max(best[0], len(cs))
        if once == (1 << n) - 1: best[1] = max(best[1], len(cs))
        for c in range(j, n):
            if not col[c] & ~once: continue
            more = twice | (once & col[c])
            if any(not col[x] & ~more for x in cs): continue
            dfs(cs + [c], c + 1, once | col[c], more)
    dfs([0], 1, col[0], 0)
    return clutter, rank(fit, *field), len(tri), best[1], best[0]
out = {}
# Rook and Shrikhande graphs on (Z/4)^2, vertex (a,b) = 4a+b.
def add(x, y): return 4*((x//4 + y//4) % 4) + (x % 4 + y % 4) % 4
def sub(y, x): return 4*((y//4 - x//4) % 4) + (y % 4 - x % 4) % 4
shr = {1, 3, 4, 5, 12, 15}
rook = {d for d in range(16) if (d//4 == 0) != (d % 4 == 0)}
for moves in (shr, rook):
    G = [{y for y in range(16) if sub(y, x) in moves} for x in range(16)]
    assert all(len(G[x]) == 6 and x not in G[x] for x in range(16))
    assert all(len(G[x] & G[y]) == 2 for x, y in combinations(range(16), 2))
Rfar = [{y for y in range(16) if sub(y, x) not in rook | {0}} for x in range(16)]
assert all([j for j, c in enumerate((0,1,4,5)) if c in Rfar[x]] == [i]
           for i, x in enumerate((5,4,1,0)))          # rook base: private rows
assert all(Rfar[x] & {0, 1, 4, 5} for x in range(16))  # ... and a cover
D = (2, 6, 7, 8, 9, 10, 11, 13, 14)
assert set(D) == set(range(1,16)) - shr
W = dict(zip(D, (1, 2, 3, 2, 1, 3, 1, 3, 2)))
B = [[W.get(sub(y, x), 0) for y in range(16)] for x in range(16)]
M = [tuple(map(int, s)) for s in ("1000002331210320", "0100003213123002",
     "0010002321310320", "0001003212133002", "0000101000001010", "0000010100000101")]
assert all(B[x][y] == reduce(operator.xor, (T4[B[x][j]][M[j][y]] for j in range(6)))
           for x in range(16) for y in range(16))         # B = B[:, :6] M over F4
far = [{y for y in range(16) if sub(y, x) in D} for x in range(16)]
out["Shrikhande"] = check(16, far, add, B, F4,
                          ((0,2), (1,3), (5,12), (4,1), (3,5), (2,0)))
# Cubelike pair on (Z/2)^5, vertex = integer in binary, group law = XOR.
S6 = (3,6,7,9,10,14,15,17,19,20,21,22,23,24,26,28,29,30,31)
S10 = (2,3,5,6,7,8,9,10,11,13,14,20,21,25,26,27,28,29,30)
spec = lambda C: Counter(sum((-1)**bin(w & s).count("1") for s in C) for w in range(32))
xor = lambda a, b: a ^ b
assert spec(S6) == spec(S10) == {19: 1, 3: 9, -1: 16, -5: 6}
assert profile(32, S6, xor) == profile(32, S10, xor) == {0: 1, 1: 19, 2: 12}
for name, C, field, wts, tri in (
        ("Gamma6", S6, Fp(2), (1,)*12, tuple(zip((2,17,7,22,21,23), (0,1,2,4,17,22)))),
        ("Gamma10", S10, F4, (2,1,2,1,1,2,1,2,1,2,2,1),
         ((9,8), (10,11), (4,0), (1,16), (3,2), (2,3), (16,1), (0,4), (8,9), (11,10)))):
    Dc = sorted(set(range(1, 32)) - set(C))
    if name == "Gamma6":
        assert all({c for _,c in tri if x ^ c in Dc} == {y} for x,y in tri)
        assert {d ^ 9 for d in Dc} == set(Dc)
    w = dict(zip(Dc, wts))
    fit = [[w.get(x ^ y, 0) for y in range(32)] for x in range(32)]
    out[name] = check(32, [{x ^ f for f in Dc} for x in range(32)], xor, fit, field, tri)
assert all(any(c ^ x in set(range(1, 32)) - set(S6) for c in (0,1,2,4,17,22))
           for x in range(32))                          # the six centres cover
# Dihedral group of order 24: (a,b) = a + 12b, (a,b)(c,d) = (a + (-1)^b c, b + d).
def dmul(i, j):
    a, b, c, d = i % 12, i // 12, j % 12, j // 12
    return (a + (-c if b else c)) % 12 + 12 * (b ^ d)
F = (1, 11, 12, 13, 15, 18)
far = [{dmul(x, f) for f in F} for x in range(24)]
assert all(x not in far[x] and all(x in far[y] for y in far[x]) for x in range(24))
assert profile(24, set(range(1, 24)) - set(F), dmul) == {0: 1, 1: 17, 2: 6}
fit = [[0] * 24 for _ in range(24)]
for x in range(24):
    for f, wt in zip(F, (1, 1, 2, 1, 1, 2)): fit[x][dmul(x, f)] = wt
out["dihedral"] = check(24, far, dmul, fit, Fp(5),
    ((0,1), (1,0), (3,4), (14,8), (15,3), (17,5), (6,7), (13,10), (9,22),
     (4,17), (2,20), (7,6), (5,23)))
for name, v in out.items():
    print(name, "clutter=%s rank=%d triangle=%d h1=%d m1=%d" % v)
assert out == {"Shrikhande": (True, 6, 6, 4, 4), "Gamma6": (False, 6, 6, 6, 6),
               "Gamma10": (True, 10, 10, 8, 8), "dihedral": (True, 13, 13, 8, 9)}
print("PASS")
\end{verbatim}
\endgroup

\end{document}